\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,booktabs,xcolor}
\definecolor{ink}{HTML}{174965}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\usepackage{fancyhdr}
\allowdisplaybreaks
\title{\color{ink}\bfseries Reconfiguring spanning trees by reflecting edges under one involution}
\author{Akram Younso\\{\small Project director and contact}\\{\small\href{mailto:AkramYounso@protonmail.com}{AkramYounso@protonmail.com}}}
\date{16 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Fix an involution of a set of $n$ vertices. Each indexed edge may be kept or reflected by the involution. Any two spanning choices can be joined in at most $\lfloor n^2/4\rfloor$ steps changing at most two indices at a time, even with one common choice fixed. Two fixed choices can force a simultaneous change of four indices. For reflection of a graceful tree, at least $\lceil n/2\rceil-1$ movable edges can be chosen independently. We characterize the minimum families by disjoint pairs of synchronized choices and prove a sharp gap to the next family size.
\end{abstract}

A graceful labeling of a tree is a bijection to the ranks $0,\ldots,m$ for which the absolute edge differences are $1,\ldots,m$, each once. Fix $n=m+1\ge2$ ranks and a graceful tree on them. Write
$\rho(i)=m-i$. For each length keep its edge or apply $\rho$ to
\textbf{both} endpoints. Keep exactly the choices giving a tree. Call
this the reflection family. Its members are trees on the given
ranks, possibly isomorphic as abstract trees. Lengths stay distinct
irrespective of connectivity. Throughout, the edges within a pair
$\{i,\rho(i)\}$ are fixed. A pin fixes an additional choice.

\textbf{Results.} Put $a=\lceil n/2\rceil-1$.

\par\noindent$\bullet$ Any two members can be joined in at most $\lfloor (m+1)^2/4\rfloor$ steps reflecting at
  most two edges per step. If they agree on any one specified edge,
  it can stay fixed. All intermediate states are in the same family.
  Two pins can force a simultaneous change of four edges.
\par\noindent$\bullet$ Some set of $a$ edges can be reflected or kept \textbf{independently},
  with every prescription extendible in the family. The set and a
  completion can be found by elimination over the rationals. For
  arbitrary prescriptions on $k\le a$ edges there are either zero
  or at least $2^{a-k}$ completions.
\par\noindent$\bullet$ The family contains at least $2^a$ trees. Either equality holds
  or there are at least $3\cdot 2^{a-1}$. In the equality case the
  entire constraint consists of disjoint pairs of edges that have
  to be switched together. All other switches are free. Both
  bounds are attained.

Compare the unit-edge exchange in~\cite{unit}
between arbitrary graceful trees on the ranks. Here each length is
restricted to its original position and a single reflection. Neither
statement keeps a prescribed abstract shape.

Equivalently, color both options of an edge by its index and seek
a spanning tree using each color once. What enables the exchange
argument is that the \emph{same} involution acts on every edge.
The counting argument uses a different feature. In coordinates
adapted to reflection, the determinant has one block of columns
on which the choices have no effect. Every nonzero term uses the
same number of columns from the remaining block. This leads both
to independent choices and to a description of the smallest families.

\section{One or two changes under an involution}

We prove the first claim for any involution $\rho$ of a finite vertex
set. There are $m$ indexed edges on $m+1$ vertices, each with two
states $uv$ and $\rho(u)\rho(v)$. The states may coincide. Different
indices may have coincident options. A valid choice is a spanning
tree, so it has no loops or parallel edges. We can retain state
bits even for coincident options. Distance counts changed bits.

\textbf{Local fact.} From any valid choice one can toggle any specified
bit, possibly toggling one other bit at the same time. Here no edge
is pinned.

Indeed orient the current edges arbitrarily and use their incidence
vectors as a basis of the zero-sum subspace. Let $M$ represent
$\rho$ in this basis. Then $M^2=I$, and toggling a set of indices $S$
is valid precisely when $\det M[S,S]\ne0$, by expanding along the
unchanged basis columns. If $M_{ii}=0$, the equality
$\sum_j M_{ij}M_{ji}=1$ gives $j\ne i$ with a nonzero principal
two-by-two determinant. If $M_{ii}\ne0$ the single toggle suffices.

\textbf{Connectivity.} Given two valid choices, with at most one pin
on which they agree, there is a path of valid choices respecting
the pin with moves of distance one or two. Each bit need change at
most $m$ times. We prove simultaneously that the number of moves
is at most $\lfloor(m+1)^2/4\rfloor$.

Proceed by induction on $m$, the empty case being immediate.
An invariant unordered edge can be contracted, inheriting the
involution on the quotient. Treehood with that edge is exactly
treehood after contraction. If its bit needs to change it can be
changed separately. The induction allows any other bits whose two
options have become the same. A vertex fixed by $\rho$ of degree
one can also be deleted, as either choice of its incident edge
attaches it as a leaf. In each reduction keep the pin if it survives.

Hence suppose there are $r$ two-element orbits and $f$ fixed vertices,
each fixed vertex of degree at least two. There are no invariant
edges. The degree of an orbit counts incidences at its members
together, and is independent of the choices. Since
$2m=4r+2f-2$, some two-element orbit has degree at most three.
It has at least two incidences in a tree. At degree two each member
is a leaf and they must take opposite incidences. Delete the two
leaves and use induction. The two edges can be toggled together
if necessary, and if pinned they are already set.

Consider a degree-three orbit $v^+,v^-$. Number its incident edges
$1,2,3$ and write their options as $v^+p_i^+$ and $v^-p_i^-$,
where $p_i^-=\rho(p_i^+)$. With this orbit removed the other
choices form a forest $F$ of two components. A local state $(s,j)$
has the two indices other than $j$ at $v^s$ and just $j$ at
$v^{-s}$. It works precisely when the two neighbors at $v^s$ are
in different components of $F$. For fixed $F,s$ the allowed
singletons $j$ thus form either an empty set or a two-element set.
Changing $j$ at the same sign costs two toggles. Changing signs and
changing $j$ together costs one.

\subsection*{If none of the three edges is pinned}

Choose a common singleton index $j$ for the two endpoint forests,
keeping their respective signs. This is possible since two subsets
of size two of a triple meet. Adjust each endpoint if necessary.
Write $i,k$ for the other two indices. Replace the three edges
by the one edge
\begin{equation*}
             p_i^+p_k^+\quad\text{or}\quad p_i^-p_k^- .
\end{equation*}
The reduced choices are trees and inherit any pin elsewhere. Use
induction between them. The bit of the new edge keeps track of $s$,
even for coincident options.

Lift a step preserving this bit with no change to the three edges.
A step changing the bit changes at most one other edge. Just before
it, move from $(s,j)$ to $(s,j')$ for the other allowed singleton
at this forest. Then go to $(-s,j)$ together with the possible
outside toggle. Both steps use at most two changes and each of
the three bits toggles just once in total.

\subsection*{If one of the three edges is pinned}

Take the pin to be edge 1 in its plus state. The possible local
states are
\begin{equation*}
 A=(+,3),\quad B=(+,2),\quad C=(-,1).
\end{equation*}
They correspond respectively to completing the outside forest to a
tree by the following fixed edge,
\begin{equation*}
 p_1^+p_2^+,\qquad p_1^+p_3^+,\qquad p_2^-p_3^-.
\end{equation*}
Write $D$ for completion by $p_2^+p_3^+$. For a given outside
forest, $D$ works exactly when just one of $A,B$ works. This
compares which pairs of three points are in different components.

From an endpoint with $D$ possible and local state $A$ or $B$ one
can reach state $C$ in one step. Apply the local fact in the
smaller tree completed by $D$, toggling that edge to its reflection,
possibly with one outside edge. In the actual tree the local change
to $C$ toggles just one bit. Conversely from $C$ one can reach a
positive state with $D$ possible in one step, by the same reasoning.

Consequently, adjusting each endpoint by at most one step, one
can arrange the \textbf{same local state} at both. Two positive states
can be made equal if at least one endpoint allows both, and
otherwise both can move to $C$. For a positive state and $C$,
move the positive one to $C$ if it allows $D$. Otherwise move
$C$ to a positive state and use the same one at the other end.

Now suppress the orbit with the indicated completion edge \textbf{pinned}
in the smaller problem. Induction lifts unchanged, with the three
original edges kept in the common local state.

This finishes the induction. In the two degree-three reductions
the smaller tree has $m-2$ edges. Each original bit changes at most
as often as one smaller bit plus the two endpoint adjustments,
or at most twice if unused. The reductions with fewer incidences
satisfy the same $m$ bound.

For the total count, reducing by one edge costs at most one extra
move. For $m\ge2$ the difference between $(m+1)^2/4$ and $m^2/4$
is at least one, and $m=1$ is immediate. Removing two leaf edges
also costs at most one extra move. In the degree-three case there
are at most two endpoint adjustments. Only changes of the new
edge can add a step during lifting, and the per-bit induction bound
limits their number to $m-2$. In the pinned reduction the lifting
costs no extra steps. In either case the total is bounded by
\[
  \left\lfloor\frac{(m-1)^2}{4}\right\rfloor + (m-2)+2
  =\left\lfloor\frac{(m+1)^2}{4}\right\rfloor .
\]
The proof constructs a path using
a single recursive call at each stage.

\textbf{Sharp pin restriction.} On $0,\ldots,7$ use $07$ and the six
movable edges in this order,
\begin{equation*}
                  06,\ 05,\ 04,\ 14,\ 12,\ 35.
\end{equation*}
A mask places each set bit in the reflected state. With the first
bit least significant, the valid masks are
$0,6,9,10,18,23,40,45,53,54,57,63$. Fix $05,14$. The only
survivors are $0,53$, differing in four places. Even without
pins the four-rank star at zero requires a simultaneous two-edge
change to reach its reflection. Indeed $03$ stays fixed, and reflecting
only $01$ or only $02$ isolates rank 1 or 2, respectively.

\section{A homogeneous signed counting function}

Return to ordinary graceful ranks. Set $r=\lfloor n/2\rfloor$,
let $q$ count the edges between complementary ranks and set $t=r-q$.
There are $d=m-q=a+t$ movable edges. Give each a variable $x_e$,
equal to $+1$ for its original placement and $-1$ for its reflection.
Orient the original edges arbitrarily and reflect their orientations
along with the edges. Let $\tau(x)$ be the determinant of their incidence
rows with a fixed column deleted. Its values are $0,\pm1$, nonzero
exactly on the family.

\textbf{Claim.} Its multilinear polynomial on the sign cube is homogeneous
of degree $t$. In particular, if
\begin{equation*}
             \tau(x)=\sum_{|B|=t} c_B \prod_{e\in B}x_e,
\end{equation*}
the number of trees is $2^d\sum_B c_B^2$. No two choices give the
same edge set, since lengths distinguish the edges.

Here is a precise formula. Use one node per rank orbit and project the
movable edges onto these nodes. Let $U$ be their oriented incidence
rows with one node column deleted. Choose a plus and a minus rank in
each pair. Let $V$ have one column for each pair \textbf{without} an
internal edge. In a row $i\to j$ put the sign of $j$ in its orbit
column and minus the sign of $i$ in its orbit column, ignoring
nonexistent columns. Then up to an overall sign,
\begin{equation*}
                \tau(x)=2^{-t}\det[U,\operatorname{diag}(x)V].      \tag{1}
\end{equation*}
In particular
\begin{equation*}
          |c_B|=2^{-t}|\det U_{\bar B}|\ |\det V_B|.                 \tag{2}
\end{equation*}

To prove (1), append to the full incidence matrix the unit row
selecting the deleted vertex, so its determinant is $\pm\tau$.
Change the column basis to indicators of orbits and the $r$ signed
differences of the two rank columns per pair. This has absolute
determinant $2^r$. Replace one orbit indicator by the all-ones
column, and expand on it, removing the appended row. The $q$ fixed
edges now have a single entry $\pm2$ on their distinct difference
columns. Expansion on these rows gives (1). Each remaining sign
acts on exactly the difference part of its incidence row. Expansion
on the last $t$ columns proves the claim. The counting formula follows
by averaging the square, since unequal monomials have zero inner
product on the sign cube.

\section{Independent prescriptions}

Take any $B$ with $c_B\ne0$, which exists since the original tree
works. Put $A=\bar B$. The projection of $A$ is a spanning tree
by (2), and \textbf{every} way of setting the $a$ bits on $A$ works
with at least $|\det V_B|$ completions. Indeed, summing over the
bits in $B$ gives
\begin{equation*}
            \sum_{x_B}\tau(x)\prod_{e\in B}x_e=2^t c_B.              \tag{3}
\end{equation*}
The terms are $0,\pm1$, and the right side is independent of all
the prescribed bits.

One can find such a partition by ordinary elimination. Start at the
original tree in (1). In each row in turn keep only its $U$ part or
only its $V$ part, retaining a nonzero determinant. One choice works
by linearity. Exactly $a$ rows must end up in the first block and
$t$ in the second. Restore the first rows with arbitrary prescribed
signs. Their $V$ parts do not change the determinant since the other
rows already span that block. For each of the other rows in turn
restore its $U$ part with one of the two choices of sign on the
$V$ part, retaining a nonzero determinant. Half the difference of
the two determinant values is the previous value. This gives
a polynomial-time completion, with matrix entries $0,\pm1$.

The following version needs no search for a smaller tree. Each
orbit with an internal edge is called an anchor, as is the singleton
orbit if present. A spanning tree $A$ of the projection certifies
(3) exactly when every component of $B$ is of one of these types.

\par\noindent$\bullet$ A tree containing exactly one anchor, including isolated anchors.
\par\noindent$\bullet$ A connected graph with one cycle, no anchor, and an odd number
  of edges of its cycle going between unlike signs at the two ends.

This is the rooted version of the signed incidence calculation
discussed by Zaslavsky~\cite{sign}. We give the argument also for
parallel edges.
Each component of the second kind doubles the guarantee in (3).
Indeed each component block of $V_B$ must be square. Its row count
equals its order minus the number of anchors, giving the two
options by connectedness. Eliminate leaves toward the anchor or
cycle. Tree blocks give absolute determinant one. On a cycle,
including a parallel pair, the two determinant terms cancel for
an even number of sign changes and add for an odd number. This
proves the test.

For $n=2r$, use parity for the two signs at each pair. Project
a pair to the rank of its even member divided by two. The even
lengths project to ordinary differences divided by two. Thus
\textbf{all} the even edges can be chosen independently whenever they
project to a tree and the projected odd edges, now \textbf{including}
the internal loops, form components with just one cycle each, of
odd length. Here a loop counts as an odd cycle. This version
preserves the two specified positions for each odd length. It is
a restricted completion criterion for the reflected projection in
the odd completion problem~\cite{odd}.

\section{Size gap and rigidity at the minimum}

The following elementary weight argument is an instance of the
classical Reed--Muller weight problem~\cite{rm}.
We include its proof.

Write $x_i=1-2z_i$. The multilinear polynomial in the $0,1$ bits
$z_i$ has integer coefficients by inclusion-exclusion from its
integer values. Hence reduction modulo two gives the indicator
of the family, of degree at most $t$. A nonzero binary polynomial
of degree at most $t$ in $d$ bits has at least $2^{d-t}$ ones.
For example, after fixing the other bits arbitrarily, summing over
the bits of a highest-degree monomial gives one modulo two. This
also gives the claimed conditional bound after any $k\le a$ pins.

The nonzero weight is either $2^{d-t}$ or at least
$3\cdot2^{d-t-1}$. For a proof, the all-ones case is immediate.
Otherwise take a largest affine subspace of zeros, of codimension
$h$. On the union of it with any other coset, an affine change
of coordinates makes the restriction $z_1 g(z_2,\ldots)$ with
$g\ne0$ of degree at most $t-1$. Indeed the first coset has value
zero throughout and the union, an affine subspace, cannot have
value zero throughout. Affine substitution over the binary field
does not increase multilinear degree. Thus for $h\ge2$ the weight
is at least
\begin{equation*}
          (2^h-1)2^{d-h-t+1}\ \ge\ 3\cdot2^{d-t-1}.
\end{equation*}
For $h=1$ recurse on $g$ with $d,t$ both decreased by one.

The weight argument alone does not identify which coordinates
are tied together. To recover them we return to the signed determinant.

Suppose now that the number of trees is exactly $2^a$. Take $A,B$
as in Section~3. Every setting of $A$ has exactly one completion, and
$|2^t c_B|=1$. For $i\in B$ this completion satisfies
\begin{equation*}
 x_i=(2^t c_B)^{-1}
       \sum_{x_B}\tau(x)\prod_{e\in B\setminus\{i\}} x_e .
\end{equation*}
By homogeneity this is a real linear form on the signs in $A$.
A linear form always taking values $\pm1$ is a signed coordinate,
by squaring and comparing coefficients. The same calculation with
two different indices removed shows their product is a homogeneous
form of degree two on $A$, which cannot be constant. Consequently
the chosen coordinates are all distinct. Since the original tree
is at all plus, the signs are positive. Thus the solution set is
given by $t$ disjoint equalities of pairs of bits, with every other
choice free. Conversely this description gives equality.

The alternating path $0,m,1,m-1,\ldots$ has $q=r$, so $t=0$ and it
attains the minimum at every order. The order-eight example in Section~1
has $a=3$ and twelve trees, attaining the gap.

\section{Relation to the full conjecture}

All the trees in a family have the same unordered pair of rank
orbits at each length. In particular every orbit's total degree
is preserved. A bijection of a target tree to the ranks puts it
in this family exactly when its edges can be matched bijectively
to the given indices with the indicated endpoint orbits and
relative signs. For fixed assignments of vertices to orbits and
edges to indices, these are binary equations in the choices of
member of each orbit. Moving to a different reflection family,
or finding those assignments for a particular target, is still
needed. The results count spanning trees and allow independent
edge choices within a family. They do not prove that every shape
appears.

\section{Computational checks}

Run \texttt{python verify\_reflected\_edge\_choices.py}.
The path constructor implements the induction
for a general involution. Its replay builds the actual graph at
each step and checks connectivity by traversal. It checks both
the per-bit bound and the quadratic bound on the number of moves.

The verifier enumerates ranked
trees independently by descending length and then groups them by
reflection. Orders two through ten give 28,571 trees in 1,482
families. It checks all 185,157 masks, comparing a signed incidence
determinant with treehood. The count is minimal in 1,113 families
and at the gap in 74. There are 49,356 checks of (2) against a
direct transform of the signed counts. Of 13,591 nonzero terms,
933 certify at least two completions per setting. Elimination
constructs 22,727 completions.

Direct search checks connectivity in 21,054 families and restrictions
to one pin, using both values. The recursion constructs 49,625
paths in these tests with 148,669 moves in total. Separate randomized
tests with arbitrary involutions through order 60 construct 1,770
paths, 1,590 of them with a pin, with 22,636 moves. These are checks
of the construction. The general statements use the arguments above.

\section*{Proof status and contributions}
Akram Younso directed the project. AI agents developed the mathematical
arguments, wrote the exposition and implemented the checks. No independent
human verification is claimed. The proofs above are mathematical arguments.
The accompanying Lean file checks the two move-count recurrences and the Boolean test for the auxiliary edge in the pinned case. It does not formalize the graph reductions or the counting theorem. The executable experiments test finite instances.
\paragraph{Reproducibility.}
The \href{https://github.com/Aky-lab/reflected-edge-choices/releases/tag/v1.0}{version 1.0 archive} includes the code and replay instructions.
The manuscript and TeX source are licensed under
\href{https://creativecommons.org/licenses/by-sa/4.0/}{CC BY-SA 4.0}.

\section*{Research support}
We welcome support for continued mathematical research, especially
access to computational resources for proof search, independent
verification and formalization. Interested laboratories can contact
the project director at the address above.
\end{document}